\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\usepackage{tikz}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\HH}{\mathcal H^1}
\newcommand{\LL}{\mathcal L^1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\pp}[1]{\left(#1\right)_+}
\newcommand{\one}{\mathbf 1}

\newcommand{\clip}{\operatorname{clip}}
\newcommand{\waste}{\mathcal W}
\newcommand{\mainbound}{2.042}
\definecolor{projblue}{RGB}{32,84,133}
\definecolor{projorange}{RGB}{157,75,27}
\title{A lower bound for the length of barriers for the unit square}
\author{Markus Kiderlen, Dpt. of Mathematics, Aarhus University, DK}
\date{11 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(Q=[-1/2,1/2]^2\). If a set \(B\subset\mathbb R^2\) has the property that any line hitting 
\(Q\) also hits \(B\), the set \(B\) is called a barrier for \(Q\). We show that any  
barrier for \(Q\) has one-dimensional
Hausdorff outer measure at least \(2.042\), improving upon existing lower bounds. The proof estimates
excess projection multiplicity by comparing changes in projection order
under coordinate shears. In diagonal coordinates it also uses the total
variation of a normalized difference of distribution functions.
An outward-rounded interval calculation certifies the bound. A uniform
projection-deficit estimate for finite segment families extends it to
arbitrary barriers. The exact checker is distributed on Zenodo.
\end{abstract}

\section{Introduction}

Let \(K\subset\mathbb R^2\) be a compact convex set. For \(u\in S^1\)
and \(x\in u^\perp\), write \(g_{x,u}=x+\mathbb R u\) and denote the
orthogonal projection of a set \(A\) onto \(u^\perp\) by \(A|u^\perp\).
A set \(B\subset\mathbb R^2\)
is a \emph{barrier} (or \emph{opaque set}) for \(K\) if every line
\(g_{x,u}\) meeting \(K\) also meets \(B\). Equivalently,
\[
 K|u^\perp\subseteq B|u^\perp\qquad\text{for all }u\in S^1.
\]
We write \(|A|=\HH(A)\), with \(\HH\) normalized to agree with
Euclidean length on segments. For an arbitrary set \(A\) this is
Hausdorff outer measure. For the centered unit square \(Q=[-1/2,1/2]^2\),
Jones' lower bound is \(\tfrac12|\partial Q|=2\); see \cite{jones}.
Kawamura, Moriyama, Otachi and Pach \cite{kawamura} obtained \(2.00002\)
for barriers given by countably many rectifiable curves. Their proof
quantifies excess projection multiplicity on the target interval and
projections outside it. Kiderlen and Pausinger
\cite[Theorem 1.2(i)]{kiderlen} improved the bound in that class to
\(|B|>2+6.3\cdot10^{-5}\). Steinerberger \cite{steinerberger}
quantified the angular concentration of barriers near Jones' bound.
Tanaka's Lean 4 formalization \cite{tanaka} proves the lower bound
\(2.001472\) for countable families of curves whose union is a barrier
for \(Q\), with length measured by the sum of their total Euclidean
variations. 

Our main result is the improved bound in Theorem~\ref{thm:main}. 

\begin{theorem}\label{thm:main}
For every barrier \(B\subset\mathbb R^2\) for \(Q\), we have \(|B|\ge\mainbound.\)
\end{theorem}

Weighted pair comparisons reduce
the relative velocity bound. An exterior projection term in the other
coordinate shear compensates for the reduction in the pair integral.
The diagonal estimates likewise couple the two orthogonal projections
through exterior contributions. These estimates enter a finite
verification of the spatial and angular inequalities.
The projection-waste principle comes from \cite{kawamura,kiderlen}.
Tanaka's crossing and cap estimates provided another starting point.

\section{Projection multiplicity and approximation by segments}\label{sec:transfer}

Following \cite[Section 2]{kiderlen}, for a line inclination \(\alpha\)
put \(v_\alpha=(\sin\alpha,-\cos\alpha)\),
\(p_\alpha(x)=\langle x,v_\alpha\rangle\), and
\(X(\alpha)=p_\alpha(X)\) for each \(X\subset\mathbb R^2\).
Set \(I_\alpha=Q(\alpha)\). For a finite family \(F\) of closed line
segments, indexed so that repetitions are allowed, write
\(B_F=\bigcup_{b\in F}b\) and \(L=\ell(F)=\sum_{b\in F}|b|\).
Define the uniform projection deficit of \(F\) relative to \(Q\) by
\[
 d_Q(F)=\sup_{\alpha\in[-\pi,\pi]}\LL(I_\alpha\setminus B_F(\alpha)).
\]
Let \(\tau_b\) be a unit tangent to \(b\) and let \(\dd\ell\) denote
the arclength element, with each member of \(F\) integrated separately.
The area formula \cite[Theorem 3.2.3]{federer}, applied to each segment
in its arclength parameter, gives the projection measure
\[
 \nu_\alpha=\sum_{b\in F}(p_\alpha)_\#
 \bigl(|\langle v_\alpha,\tau_b\rangle|\,\HH\!\lfloor b\bigr)
 =N_\alpha\,\LL .
\]
For almost every \(s\), the density \(N_\alpha(s)\) counts, with
repetitions, the segments meeting \(p_\alpha^{-1}(\{s\})\).
For a finite union of segments or a subfamily \(C\), put
\[
 \waste_Q(C)=\ell(C)-\frac14\int_{-\pi}^{\pi}
    \LL\bigl(C(\alpha)\cap I_\alpha\bigr)\dd\alpha,
\]
where \(\ell(C)=|C|\) for a set, and for a subfamily \(\ell(C)\) is the
sum of segment lengths and \(C(\alpha)\) is the projection of its union.
This is the average projection waste of \cite{sidelocal}, in the form
of the projection integral of \cite[Lemma 2.1]{kiderlen}. By subadditivity
of projected length, \(\waste_Q\) is superadditive on essentially disjoint
sets or disjoint subfamilies. If \(B_F\) is a barrier for \(Q\), then
\(\nu_\alpha-\LL\!\lfloor I_\alpha\) is a nonnegative measure.
Using \(\int_{-\pi}^{\pi}|\langle v_\alpha,\tau_b\rangle|\dd\alpha=4\)
and Cauchy's projection formula gives
\[
 L-\tfrac12|\partial Q|=\frac14\int_{-\pi}^{\pi}\!
 \left[\int_{I_\alpha}(N_\alpha(s)-1)\dd s+
       \int_{\mathbb R\setminus I_\alpha}N_\alpha(s)\dd s\right]\dd\alpha.
\]
The two integrals measure excess multiplicity on the target interval
and total multiplicity on its complement (Figure~\ref{fig:projection}).

\begin{figure}[!t]
 \centering
 \begin{tikzpicture}[x=5cm,y=5cm,font=\small]
  \fill[projblue!5] (-.5,-.5) rectangle (.5,.5);
  \draw[semithick] (-.5,-.5) rectangle (.5,.5);
  \node[anchor=north west] at (-.48,.46) {\(Q\)};
  \foreach \x in {-.31,.02,.56}
   \draw[gray,densely dashed] (\x,-.73) -- (\x,.63);
  \draw[projblue,line width=1.8pt] (-.58,.22) -- (.15,.58);
  \draw[projorange,line width=1.8pt] (-.12,-.16) -- (.59,.10);
  \node[projblue,above right] at (.15,.58) {\(b_1\)};
  \node[projorange,right] at (.61,.10) {\(b_2\)};
  \draw[->,semithick] (-.75,-.73) -- (.83,-.73) node[right] {\(s\)};
  \draw[black,line width=1.6pt] (-.5,-.73) -- (.5,-.73);
  \draw[projblue,line width=1.6pt] (-.58,-.86) -- (.15,-.86);
  \draw[projorange,line width=1.6pt] (-.12,-.95) -- (.59,-.95);
  \fill[projblue!16] (-.12,-1.13) rectangle (.15,-1.04);
  \fill[projorange!25] (-.58,-1.13) rectangle (-.5,-1.04);
  \fill[projorange!25] (.5,-1.13) rectangle (.59,-1.04);
  \node[below] at (.015,-1.14) {overlap};
  \node[below] at (.545,-1.14) {exterior};
  \node[right] at (.61,-.87) {\(\scriptstyle b_1(\pi/2)\)};
  \node[right] at (.61,-.97) {\(\scriptstyle b_2(\pi/2)\)};
  \node[below] at (-.31,-.74) {\(\scriptstyle I_{\pi/2}\)};
 \end{tikzpicture}
 \caption{Projection multiplicity for \(\alpha=\pi/2\), for which
 \(p_{\pi/2}(x,y)=x\). The middle dashed line meets \(Q\) and both
 segments, so the two displayed segments contribute one unit of excess
 multiplicity at this offset. The right dashed line meets one segment
 and its offset lies outside \(I_{\pi/2}\). The shaded intervals show where
 these two segments contribute overlap or exterior multiplicity.}
 \label{fig:projection}
\end{figure}

\begin{samepage}
Put \(L_*=\mainbound\). The reduction below shows that it suffices to
prove the existence of \(\varepsilon_0>0\), depending only on \(Q\) and
\(L_*\), such that
\begin{equation}\label{eq:uniform-deficit}
 d_Q(F)\ge\varepsilon_0
 \quad\text{for every finite segment family }F\text{ with }\ell(F)=L_*.
\end{equation}

\begin{lemma}\label{lem:approx}
Let \(B\) be a barrier for \(Q\) with \(|B|<\infty\). For each
\(\varepsilon>0\) there is a finite segment family \(F_\varepsilon\)
with \(\ell(F_\varepsilon)\le |B|+\varepsilon\) and
\(d_Q(F_\varepsilon)\le\varepsilon\).
\end{lemma}
\end{samepage}

\begin{proof}
By Borel regularity choose \(B^\sharp\supseteq B\) Borel with
\(\HH(B^\sharp)=|B|\) \cite[Theorems 4.2(2) and 4.4(1)]{mattila}.
The rectifiable decomposition \cite[Theorem 15.6]{mattila} gives a
disjoint decomposition \(B^\sharp=R\cup P\), where \(R\) is Borel and
countably \(1\)-rectifiable and \(P\) is Borel and purely
\(1\)-unrectifiable. By the Besicovitch--Federer projection theorem
\cite[Theorem 18.1]{mattila}, \(\LL(P(\alpha))=0\) for almost every
\(\alpha\). Thus \(\LL(I_\alpha\setminus R(\alpha))=0\) for almost
every \(\alpha\).

Cover \(R\) up to an \(\HH\)-null set by countably many compact
injective regular \(C^1\) arcs \cite[Theorem 3.2.29]{federer}.
Assign each covered point to the first arc containing it. The assigned
sets are disjoint, so the sum of the measures of their arclength
preimages is at most \(|B|\), by the area formula
\cite[Section 3.2.3]{federer}. Cover these preimages by countably many
closed parameter intervals of total length at most
\(|B|+\varepsilon\). Discard a tail of subarcs of total length less
than \(\varepsilon/2\). The omitted subarcs can contribute at most
that much projected length in any direction.

Replace the remaining finitely many subarcs by inscribed polygonal
paths. The projection of each path or subarc is an interval. If their
Hausdorff distance is at most \(\eta\), the corresponding projection
endpoints differ by at most \(\eta\) uniformly in \(\alpha\). Choose
the approximations so that the sum of the projection losses is at most
\(\varepsilon/2\). The inscribed polygonal paths have at most the length
of the subarcs. Their segments form \(F_\varepsilon\). The endpoints
of each projected segment depend continuously on \(\alpha\), and hence
so does \(\LL(I_\alpha\setminus B_{F_\varepsilon}(\alpha))\). The bound
by \(\varepsilon\) for almost every \(\alpha\) therefore holds for all
\(\alpha\).
\end{proof}

Indeed, if \(|B|<L_*\), choose \(0<\varepsilon<L_*-|B|\). Adjoin a
segment of length \(L_*-\ell(F_\varepsilon)\) to \(F_\varepsilon\).
The resulting family has length \(L_*\) and its projection deficit
is at most \(\varepsilon\). This contradicts
\eqref{eq:uniform-deficit} for \(\varepsilon<\varepsilon_0\).
The next sections derive necessary inequalities in the zero-deficit
case. Section~\ref{sec:certificate} tracks the errors for
\(d_Q(F)>0\) and proves \eqref{eq:uniform-deficit}.

\section{Orientation measure and angular moment inequalities}\label{sec:angular}

Write \(L=2+\delta\). Define the even orientation measure of
the segment family, of total mass \(2L\), by
\[
 S^*(F,\cdot)=\sum_{b\in F}|b|(\delta_{n_b}+\delta_{-n_b}),
\]
where \(n_b\) is either unit normal to \(b\) and \(\delta_n\) is the
Dirac measure at \(n\). For a unit vector, let \(a\in[0,\pi/4]\) denote
the smaller unoriented angle with a coordinate axis. This angle is the
same for a unit tangent and a unit normal to the same segment. In
particular \(\cos a=\max(|\tau_1|,|\tau_2|)\) and
\(\sin a=\min(|\tau_1|,|\tau_2|)\). Let \(t=\tan a\) and let
\(\mu=\tfrac12 t_\#(\cos a\,S^*(F,\cdot))\) be the push-forward
measure on \([0,1]\). Equivalently, on each segment push forward
\(\cos a\,\dd\ell\) by \(t\) and add the resulting measures.
With \(f(t)=\sqrt{1+t^2}-1\), write
\begin{align*}
 M&=\mu([0,1])=2+e, & S&=\int t\dd\mu=\int \sin a\,\dd\ell,\\
 M_2&=\int t^2\dd\mu, & E&=\delta-e=\int(1-\cos a)\dd\ell=\int f(t)\dd\mu .
\end{align*}
Here \(S\) and \(E\) are the quantities denoted \(A\) and \(q\)
in \cite[(2.7)]{sidelocal}. The sum of projected lengths, counted
with multiplicity, for the two unnormalized diagonal projections
\(x+y\) and \(x-y\) is \(2M\). Hence \(e\ge0\).
Cauchy--Schwarz, the triangle inequality for the mean of
\((1,t)\), and \(t^2=2f+f^2\) give
\begin{equation}\label{eq:moments}
 \begin{split}
 &0\le e\le\delta,\qquad S^2\le L^2-M^2,\qquad
 S^2/M\le M_2\le\min\{S,(1+\sqrt2)E\},\\
 &2E+E^2/M\le M_2\le4E+2E^2/M-S^2/M .
 \end{split}
\end{equation}
For the last upper bound apply the \(1/\sqrt2\)-Lipschitz bound on
\(f\) to the variance formula with two independent samples.
The verifier also integrates the lower and upper quadratic
Hermite interpolants of \(f\) that match value and derivative at
an interior contact and match value at \(1\) or \(0\), respectively.
Their signs follow from \(f'''(t)=-3t/(1+t^2)^{5/2}\).
The sharp lower angular bound used in the rank test is obtained
by taking the contact \(u=(S-M_2)/(M-S)\) and the endpoint \(1\).
The measure on \(\{u,1\}\) matching the first two moments gives
\[
 L\ \ge\
 \frac{(M-S)\sqrt{(M-S)^2+(S-M_2)^2}+\sqrt2(M M_2-S^2)}
      {M-2S+M_2}.
\]
The degenerate case \(M=S\) follows directly from \(t=1\) almost
everywhere.

For \(|k|\le1\) use the unnormalized projections
\(p_{H,k}(x,y)=x+ky\) and \(p_{V,k}(x,y)=y+kx\).
Each is, up to sign, \(\sqrt{1+k^2}\) times a map \(p_\alpha\).
Put \(R_s=\int(t-s)_+\dd\mu\). The sum of the four projection excesses
of the two shears at \(k=\pm s\), where surplus means full mass
minus target length, is
\begin{equation}\label{eq:surplus}
 \Delta(s)=2(1+s)e+2R_s,\qquad
 \int_0^1\Delta(s)\dd s=3e+M_2=:Z .
\end{equation}
Indeed, for each tangent the sum of its projected amplitudes
is \(2\cos a\,[1+s+(t-s)_+]\), and each projection of \(Q\)
has length \(1+s\).

Let \(p(z)=\langle v,z\rangle\) be a nonzero linear projection and
let \(h\) be a nonnegative piecewise-linear test function. In the
zero-deficit case, testing the projection measure against \(h\) gives
\begin{equation}\label{eq:hats}
 \int h(v\cdot z)|v\cdot\tau|\dd\ell
 \ \ge\ \int_{p(Q)}h(q)\dd q.
\end{equation}
The spatial certificates add weighted instances of
\eqref{eq:hats}. Their pointwise upper bounds are affine in
position on each cell of a finite arrangement, so it suffices to
check vertices and, where needed, slopes of unbounded cells.
After tangent signs and the major axis are fixed, the normalized
projection amplitude \(|\langle v,\tau\rangle|/\cos a\)
is piecewise affine in \(t\). The same normalization turns the quadratic
moment into \(t^2\) and length into \(\sqrt{1+t^2}\).
Secants and tangents with rationally bounded coefficients
give an exact verifier over each tangent interval. The program
checks the pointwise price before integrating, so the fitted
weights can be regarded as supplied data.

\section{Projection order in the coordinate shears}\label{sec:owners}

Fix the centered square \(C_c=[-c,c]^2\). The horizontal and
vertical portions \(B_h\) and \(B_v\) consist of segments whose
tangent is closer to the horizontal or vertical axis, respectively.
Assign diagonal ties to \(B_h\). We follow their marked arclength
measure \(\dd m=(\cos a-\sin a)\dd\ell\), which vanishes for diagonal
segments. Restrict it to \(C_c\). Write \(\beta\) for the discarded
marked length, \(W=2+e-S-\beta\) for the retained marked length, and
\[
 A=\int_{C_c} (|z|-|n|)_+\dd m ,
\]
where \(z\) and \(n\) are the coordinates parallel and perpendicular
to the major axis. Divide each class into signs by \(n\).
At \(n=0\), allocate equal masses to the two signs using
disjoint subsegments. For nested cores do this in each
successive annulus so the assignments agree. Let
\(\eta_H,\eta_V\) be the two signed half-differences and
\(\eta=\max(|\eta_H|,|\eta_V|)\). The quantity \(A\) is the sum of the
wrong-side distance moments for the two diagonal projections.
A mark labeled \(+\) is assigned to the positive half-line at
\(k=1\) and the negative half-line at \(k=-1\) in its own shear.
Use the physical sign of \(x-y\) when the vertical endpoint
coordinate is reversed.

\subsection{Quantile packing and crossing bounds}

In the horizontal class write \(p_k=p_{H,k}\). The shear \(p_k\) moves
each projected point with velocity \(y\). In the vertical
class the shear is \(y+kx\) and the velocity is \(x\).
Overlap between the upper and lower portions of \(B_h\), or
between the left and right portions of \(B_v\), means that a
line in that shear direction meets both portions.
Figure~\ref{fig:shear} depicts a reversal of the order of two projected
coordinates as \(k\) varies.

\begin{figure}[tbp]
 \centering
 \begin{tikzpicture}[font=\small]
  \pgfmathsetmacro{\kstar}{22/35}
  \begin{scope}[x=4.2cm,y=4.2cm]
   \fill[projblue!5] (-.5,-.5) rectangle (.5,.5);
   \draw[semithick] (-.5,-.5) rectangle (.5,.5);
   \draw[gray,densely dashed] (-.22,.35)--(-.22,-.63);
   \draw[gray,densely dashed] (.22,-.35)--(.22,-.63);
   \draw[gray,semithick] (-.35,{.35/\kstar})--(.35,{-.35/\kstar});
   \node[above left] at (-.35,{.35/\kstar}) {\(g_*\)};
   \draw[->] (-.57,-.63)--(.57,-.63) node[right] {\(p_0\)};
   \fill[projblue] (-.22,.35) circle[radius=2pt];
   \fill[projorange] (.22,-.35) circle[radius=2pt];
   \node[projblue,right] at (-.22,.35) {\(P_+\)};
   \node[projorange,left] at (.22,-.35) {\(P_-\)};
   \node[anchor=north east] at (.47,.46) {\(Q\)};
  \end{scope}
  \begin{scope}[shift={(6.0cm,0cm)},x=2.0cm,y=4.2cm]
   \draw[->] (-1.12,0)--(1.23,0) node[right] {\(k\)};
   \draw[->] (0,-.65)--(0,.65) node[above] {\(s\)};
   \foreach \k in {-1,1}{
    \draw (\k,.023)--(\k,-.023);
    \node[below=1.5pt] at (\k,0) {\(\k\)};
   }
   \draw[projblue,line width=1.15pt] (-1,-.57)--(1,.13);
   \draw[projorange,line width=1.15pt] (-1,.57)--(1,-.13);
   \fill[black] (\kstar,0) circle[radius=1.7pt];
   \node[below] at (\kstar,-.025) {\(k_*\)};
   \node[anchor=west,projblue] at (1.01,.14) {\(p_k(P_+)\)};
   \node[anchor=west,projorange] at (1.01,-.14) {\(p_k(P_-)\)};
  \end{scope}
 \end{tikzpicture}
 \caption{Two points in opposite halves of the horizontal class. At
 \(k_*=22/35\) their projected coordinates coincide at zero. The line
 \(g_* = \{(x,y):x+k_*y=0\}\) in the left panel is the common fibre.
 For segment portions, the argument below bounds the mass of pairs
 changing order using an upper bound on relative velocity and the
 shear integral of the overlap of their packed projection densities.}
 \label{fig:shear}
\end{figure}

If \(X(s)\) is a right-continuous source quantile, indexed by
mass \(s\), use the right-packed quantile
\[
 Y(s)=s+\sup_{u\le s}\bigl(X(u)-u\bigr).
\]
Its density is at most one. In distribution-function coordinates
the packed cumulative mass at \(x\) is
\(x+\inf_{z\le x}(G(z)-z)\), with \(G\) the source cumulative mass.
It follows by differentiating off the contact set and on it
that the packed density dominates the source density clipped at
one. The displacement is at most \(\int(g-1)_+\), where \(g\)
is the source density. Reflection gives left packing. If the
unpacked quantiles have all their velocities in an interval,
the same bounds hold after packing, since the supremum preserves
the two one-sided Lipschitz bounds.

Compare packed groups, using an edge \(ij\) for each pair of groups
being compared. Differentiating a smoothed step function of the
difference of their positions bounds the change in order by
the one-sided relative velocity bound times the integral of
\(f_if_j\), with \(f_i,f_j\) their packed densities. One can first
use smooth bounded kernels, apply Fubini, and pass to the limit
in their convolution with the bounded densities. For a forest of
comparisons the pointwise estimate
\begin{equation}\label{eq:forest}
 \sum_{ij\ {\rm edge}} f_if_j
 \ \le\ \sum_i f_i-1+\prod_i(1-f_i)
\end{equation}
follows by sampling vertices independently with probabilities
\(f_i\). A nonempty induced forest has at most its vertex count
minus one in edges. Where the true source densities are \(n_i\)
and the marked densities \(g_i\le n_i\), the complement product
is bounded by the uncovered part of the target density plus the
unused source there. For finite lists the true projected
densities are integer multiplicities.
At a covered offset choose any covering source. If it is among
the groups, its unused density is at least \(1-g_i\) for a
contribution \(g_i\le1\), while \(f_i\) dominates the corresponding
clipped total mark density. If it is outside the groups it
contributes a full unit of unused projected multiplicity. On covered target
offsets \(\prod(1-f_i)\le\sum_i(n_i-g_i)+n_{\mathrm{out}}\).
Integrate and use preservation of each group's mass to charge
\eqref{eq:forest} to true surplus. Outside the target one simply
charges \(\sum_i f_i\). This leaves room to subtract true exterior
projection length from portions omitted from the groups. When a mark can
exceed its own true contribution, add the positive excess to
the charge. This variant will be used in diagonal coordinates.

\subsection{Multiplicity bounds at the diagonal endpoints}

At each physical diagonal the wrong order pairs are those with
a nominally negative mark to the right of a nominally positive
mark. Joint packing preserves all pair orders. In a joint density
at most one let \(q,p\) be the nominal and actual positive masses,
and let \(a_-,a_+\) be the amounts of nominally positive and
negative mass on the wrong side of zero. Wrong pairs in a half
are bounded by its wrong-side moment minus the within-sign
triangle of area \(a_\pm^2/2\). The two wrong masses pair across
zero in \(a_-a_+\) ways. Thus the wrong-pair bound is
\(A_j-(q-p)^2/2\). The two products of opposing group sizes
sum to at least \(W^2/8-\eta_H^2-\eta_V^2\).
The nominal half-mass deviations at the endpoints are
\(x_+=\eta_H+\eta_V\), \(x_-=-\eta_H+\eta_V\), so subtraction of
\(x_+^2/2+x_-^2/2\) cancels the last two squares.

Write the full endpoint surpluses as \(e\pm D\), \(|D|\le e\).
The raw missing mark mass in the two target halves is at most
\(S+\beta\pm D\) in each half, in the sense that its
capacity-one retained mass is at least \(1-S-\beta\mp D\).
This follows by subtracting the discarded weights from full
coverage, using that the projected length counted with
multiplicity minus the retained marked length
is \(S+\beta\pm D\). Separate and joint packing preserve this
lower bound on clipped half capacity. Hence the actual half
deviations after both packings are bounded in absolute value by
\(c_\pm=(e+S+\beta)/2\pm D\). Put
\[
 f_c(u)=\tfrac12\bigl[u^2-(u-c)_+^2\bigr]\quad(u\ge0),\qquad
 G=(e+S+\beta)^2/2+2e^2 .
\]
The remaining endpoint error is bounded by
\(\min\{f_{(3e+S+\beta)/2}(2\eta),\sqrt{2AG}+G/2\}\).
For the first bound use
\(\{|x_+|,|x_-|\}=\{h+j,h-j\}\), where \(h\ge j\) are the
sorted absolute half-differences, and convexity of \(f_c\) in
its argument. For the second, the raw half-capacity bound shows
that \((|x_\pm|-c_\pm)_+\le\sqrt{2A_\pm}\). Indeed, that much
wrong-side mass is needed in the clipped density, whose first
moment is at least half the square of its mass. Expand
\(f_{c_\pm}(|x_\pm|)\) using this bound and use
\(c_+^2+c_-^2\le G\).

Writing \(P_*\) for the packed wrong-side moment bound and
\(C_{\rm raw}\) for the crossing charge gives the necessary test
\begin{equation}\label{eq:raw}
 \frac{W^2}{8}\le C_{\rm raw}+P_*+
       \min\{f_{(3e+S+\beta)/2}(2\eta),\sqrt{2AG}+G/2\}.
\end{equation}
Details of the packing charges and the crossing budgets are in
Appendix~\ref{app:kinetic}.

A second version removes from the raw marks any excess over
density one at both physical diagonals and all mass outside
their target intervals. These removals cost at most \(2e\).
The result has support in \(|x|+|y|\le1\) and joint density at
most one at both endpoints. Let \(W'\) be its mass, so
\(W'\ge2-e-S-\beta\). Joint endpoint packing is unnecessary.
The absolute positive half deviation is at most
\(c_b=(e+S+\beta)/2\), since each half holds at most one.
Thinning changes the two signed half-differences by at most
\(e\) in their sum of absolute changes. The two expected
deviations in absolute value are bounded by \(h+j+e\) and
\(h-j+e\). Maximizing the sum of the two convex remainders over
\(0\le j\le h\) gives the bilateral test
\begin{equation}\label{eq:bilateral}
 \frac{(2-e-S-\beta)^2}{8}\le
 C_{\rm bil}+A+
 \min\left\{ f_{c_b}(2\eta+e)+f_{c_b}(e),\
             \sqrt{2AG_b}+G_b/2\right\},\qquad G_b=2c_b^2 .
\end{equation}
The squared lower mass here is used on the range
\(2-e-S-\beta\ge0\).
The ordinary spatial certificates bound
\(A+p\eta\le a_0+a_\delta\delta+a_ee-a_SS-a_\beta\beta-a_2 M_2\).
Across nested cores of halfwidths \(c_1<c_2\), with exterior
masses \(\beta_1,\beta_2\), the change of \(\eta\) is at most
\((\beta_1-\beta_2)/2\) and \(A_2-A_1\) lies in
\([0,c_2(\beta_1-\beta_2)]\). The imbalance certificate at
halfwidth \(0.88\) is
\[
 2\eta\le
 \frac{1078215692323}{3179930000000}+
 \frac{1657447}{125000}\delta-
 \frac{1700451}{500000}e-
 \frac{1018221}{1000000}S .
\]

\subsection{Endpoint-dependent sign labels}\label{sec:relabel}

On the thinned measure let \(z_+\) and \(z_-\) be the differences
between the marked length projected onto the positive half-line
and half the total marked length, for \(x+y\) and \(x-y\),
respectively. For the order
calculation we can label each class at any transverse threshold.
Given signed mass differences \(d_H,d_V\), the expected
deviations are \(x_+=(d_H+d_V)/2\) and \(x_-=(-d_H+d_V)/2\).
Set \(\lambda_H=(z_+-z_-)/2\), \(\lambda_V=(z_++z_-)/2\).
Expanding the two squares in the endpoint formula leaves
\[
 \lambda_Hd_H+\lambda_Vd_V-\lambda_H^2-\lambda_V^2,
 \qquad |\lambda_H|+|\lambda_V|\le c_b .
\]
For a mark in a class with coordinates \((z,n)\), the sum of
the two wrong-side moments if it is labeled \(\sigma\) is
\(\max(|z|,|n|)-\sigma n\). Its linear imbalance charge adds
\(\sigma\lambda_i\). Minimizing pointwise gives the label
\(\operatorname{sign}(n-\lambda_i)\) and the necessary inequality
\begin{equation}\label{eq:price}
 \frac{(W')^2}{8}\le
  C_{\rm bil}+\int
   \bigl(\max(|z|,|n|)-|n-\lambda_i|\bigr)\dd m'
  -\lambda_H^2-\lambda_V^2 .
\end{equation}
This holds for the chosen labels since the group velocity
bounds did not use the signs of \(n\). Coordinate symmetries
reduce the threshold search to \(\lambda_H\ge\lambda_V\ge0\).
On a threshold rectangle replace \(|n-\lambda_i|\) by the distance
to its corresponding interval and use its lower endpoint
squared for the negative quadratic term. The retained integral
is then bounded using the projection certificates and the
known cost of exterior or deleted marks. The scalar tangent
\(u=8/5\) for \(W'\) is useful here:
\[
 \frac{(W')^2}{8}\ \ge\ \frac{uW'}4-\frac{u^2}{8}
       +\frac{\pp{2-e-S-\beta-u}^2}{8}.
\]
The detailed pointwise prices and the common exterior rebate
are as follows. Put \(\mu=u/4\), let \(h\) be the largest
threshold in the rectangle, and denote the capped price above
by \(g(z,n)\). If \(q\) is the surviving fraction of a physical
mark, then \(q=0\) outside the diamond and
\(\int(1-q)\dd m\le2e\) before cropping. Subtract
\((\mu+h)(1-q)\) from the price \((g-\mu)q\) in the core,
add \(\mu\) per unit full mark, and add back
\((\mu+h)2e\). Maximization over \(q\) gives the pointwise
prices \(g\) in the core inside the diamond, \(\mu\) outside
the core inside the diamond, and \(-h\) off the diamond.
Subtract the appropriate exterior projection contribution from the
price outside the core. When a row uses upper bounds on the
retained diagonal projections, insert their negative
piecewise-linear hats into the price at \(q=1\) and add
their integrals against unit density on \([-1,1]\).
A row may also use the wedge tests
\(\psi_H=\operatorname{sign}(y)\one_{|y|>|x|}\) and
\(\psi_V=\operatorname{sign}(x)\one_{|x|>|y|}\), whose
retained integrals are \(2\lambda_H,2\lambda_V\).
The difference between original and retained integrals is
bounded by the removed mass times the maximal absolute
wedge price since the wedges are disjoint.

At core halfwidth \(0.88\) the original spatial inequalities
use either the uniform exterior coefficient
\(2D_0\kappa(0.38)<0.718\), or the coefficients \(0.7943\)
and \(9/8\) according to whether the major axis is an exterior
coordinate. The localized estimate of Appendix~\ref{app:kinetic}
gives \(0.852652\) uniformly. In the aligned case the
exterior coefficient is at least
\((9/8)\min(4\cdot0.38,1+0.38,2)=1.5525\)
when the other coordinate has absolute value at most \(1/2\),
and at least \(27/16\) otherwise. Thus the original spatial
inequalities can be used with an additional exterior contribution
of \(s\) per unit of discarded marked length. This contribution
combines with the quadratic surplus above the tangent for \(W'\).
In a threshold rectangle
with lower endpoints \(l_H,l_V\), minimize
\[
 s\beta+\pp{2-e-S-\beta-u}^2/8
 \quad\text{over}\quad
 \beta\ge\max(0,2(l_H+l_V)-e-S),
\]
with \(s=0.852652-0.718\) for the rows using the original
uniform coefficient, and \(s=0.852652-0.7943\) for those
using the two orientation-dependent coefficients. The minimum occurs at
the larger of the lower endpoint and \(2-e-S-u-4s\).
The remaining angular band prices used with these rows are given in
\texttt{literature\_relabel\_contractor.md}.

\section{The diagonal rank inequalities}\label{sec:rank}

Use orthonormal diagonal coordinates \(u,v\), with
\(Q=\{|u|+|v|\le r\}\), \(r=1/\sqrt2\), and \(I=[-r,r]\).
For the signed tangent components \(\alpha,\beta\) write
\(a_1=|\alpha|\), \(b_1=|\beta|\). The coordinate-projection excesses
\(E_u=\int a_1\dd\ell-2r\) and \(E_v=\int b_1\dd\ell-2r\)
sum to \(\sqrt2 e\). Select physical marks \(\lambda_0\) from
the \(a_1\)-measure with initial projection equal to Lebesgue
measure \(U\) on \(I\). This can be done by prioritizing segments
in the finite arrangement of projected endpoints.

For \(0<k\le1/5\) and a sign \(\varepsilon\), let \(P\) be
the pushforward of \(\lambda_0\) under \(p=u+\varepsilon kv\).
If \(F_\mu\) is the cumulative distribution of a measure, define
\[
 Y(p)=\frac{F_U(p)-F_P(p)}{\varepsilon k}.
\]
For generic \(k\) the function is continuous, is zero outside a
compact interval, and has range \(J=[c-T,c+T]\).
Write \(S_\varepsilon\) for the full endpoint projection excess
for \(p\). For any bounded nonnegative \(H\),
\begin{equation}\label{eq:tv}
 2\int_J H(y)\dd y
 \le\int H(Y)|\dd Y|
 \le\int H(Y(p))b_1\dd\ell+
                \|H\|_\infty(E_u+S_\varepsilon)/k .
\end{equation}
The first inequality follows by passing from zero to both extrema
and returning to zero. For the second, insert the full projection measure
\(\nu\) between \(U\) and \(P\). The signed difference \(U-\nu\)
has total variation \(S_\varepsilon\). The change on selected
sources costs at most \(k b_1\dd\ell\), and the discarded sources
contribute at most \(a_1+k b_1\) per unit length. The discarded
\(a_1\)-mass is \(E_u\).

Choose \(0\le d\le r/2\) and define
\[
 \phi(v)=(|v-c|-d)_+,\quad
 H(v)=(\phi(c+T)-\phi(v))_+,\quad
 G_1(v)=(\phi(v)-\phi(c+T))_+ .
\]
This choice makes \(H\) flat on a central interval. For \(Y\in J\),
convexity of \(\phi\) gives
\[
 H(Y)-H(v)+G_1(v)\le
  (\one_{v>c+d}-\one_{v<c-d})(v-Y).
\]
In \eqref{eq:tv} use this bound on \(|v|\le r\).
The full \(v\)-projection there dominates \(U\); its interior
surplus, added to the exterior \(b_1\)-mass, is \(E_v\).
Consequently \(B_d=2\int_J H-\int_I H+\int_I G_1\) is bounded
above by the signed comparison integral over \(|v|\le r\)
plus \((T-d)_+[(E_u+S_\varepsilon)/k+E_v]\).

Here are the quantities used to bound that comparison.
Let \(\lambda=11/9\); on \(b_1>a_1\) put \(z=a_1/b_1\) and
\[
 \dd q_b=b_1\frac{(1-\lambda z)^2}{1+z}\dd\ell,\qquad
 A_1=\gamma_C q_b+CE_u,\qquad
 \gamma_C=\max_{0\le z\le1/C}\frac{(1-Cz)(1+z)}{(1-\lambda z)^2},
\]
where \(C>\lambda\) caps the ratio \(b_1/a_1\).
The mass of \(b_1\) not accounted for by
\(\min(C,b_1/a_1)\dd\lambda_0\) is at most \(A_1\).
Its comparison cost is bounded by \((r-d+|c|)A_1\) using
\(\phi(v)-\phi(Y)\le\phi(v)\).
The budgets from the two charts satisfy
\[
 q_b(u,v)+q_b(v,u)\le\sqrt2(100M_2-20S+M)/81 .
\]
In fact the ratio of the two absolute diagonal components of
a physical tangent with minor ratio \(t\) is \((1-t)/(1+t)\);
substitution yields this bound. The mean endpoint projection excess
is at most \(E_u+kq_b\). For soft selected marks \((1-\lambda k)a_1\),
the mean total coverage charge along the shear is
\(Q_1=E_u+kq_b/2\). The exact one-variable inequalities for these
two bounds, and for clipping below, are in the certificate
derivation \texttt{dual-rank-contractor.md}.

For each layer of
\(\min(C,b_1/a_1)=\int_0^C\one_{b_1/a_1>s}\dd s\), divide tested
interior marks into \(A_+,A_-\) by the sign of the test.
Split the other interior marks into \(B_+,B_-\) at \(c\), and
split exterior marks into \(N_+,N_-\) by exterior sign and then
into fine velocity bins. With \(V=(\clip_I(p)-u)/(\varepsilon k)\),
\[
 V-Y(p)=\frac{F_P(p)-F_U(u)}{\varepsilon k}
\]
is the normalized endpoint change in pair order. Comparisons
internal to either active group cancel. The two forests of
possible favorable comparisons have edges
\[
 \begin{split}
 &A_+A_-,\ A_+B_-,\ A_-B_+,\ A_+N_-,\ A_-N_+,\\
 &A_+A_-,\ A_+B_+,\ A_-B_- .
 \end{split}
\]
At positive shear pack positive active groups right and negative
ones left, choosing the other directions by adjacency in each
forest. Reverse these choices for the negative shear.
The initial density is at most one. At the endpoint each such
packing increases the favorable order differences. Give each
exterior edge weight at most \((R+r)/(|v|+r)\) for \(R\ge r\),
capped by one. The two weighted speed bounds are \(R+r\) and
\(2r\). Apply \eqref{eq:forest} to the soft marks and divide
by their scale squared. The resulting comparison charge is
\(C(R+3r)Q_1/(1-\lambda k)^2\).

Let \(F_R=\int (|v|-R)_+/(|v|+r)\dd\lambda_0\). A pair can
reverse its original order on at most one shear sign. For an
exterior sign the union of possible tested partners in the
two sweeps has capped \(b_1\)-mass at most
\(r-d+\max_\varepsilon|c_\varepsilon|+E_v\).
Thus the discarded exterior comparisons cost at most this
quantity times \(F_R/(2k)\). Replacing \(V\) by \(v\) costs at
most \(CD_k\). On the interior a mark can spill on at most
one shear sign, and its shortfall is at most
\((r-\operatorname{dist}(u,\partial I)/k)_+\).
Filling the nearest boundary strips first gives
\(D_k\le rs-s^2/(2k)\) with \(s=\min(s_0,kr)\), where the
program uses the bound
\(s_0=B_0(E_u+kq_b)+G_0q_b/2\) from the pointwise tangent test
\(a_1\le B_0|\alpha\pm k\beta|+G_0\,\dd q_b/\dd\ell\).
It verifies the coefficients of this test before using them.

Put \(a_\varepsilon=(E_u+S_\varepsilon)/(2k)+E_v/2\) and
use \(b_\varepsilon=A_1\) for the smaller \(|c_\varepsilon|\),
\(b_\varepsilon=A_1+F_R/k\) for the larger. Combining the
comparison bounds proves
\begin{align*}
 \operatorname{mean}\bigl[B_d-a_\varepsilon(2T-2d)_+
                   -b_\varepsilon|c_\varepsilon|\bigr]
 \le{}&(r-d)A_1+
     C\bigl[(R+3r)Q_1/(1-\lambda k)^2+D_k\bigr]\\
 &+(r-d+E_v)F_R/(2k).
\end{align*}
The function \(\int_I\phi\) is even and convex and equals
\((r-d)^2+c^2\) for \(|c|\le r-d\). Therefore its difference
from \(b|c|\) is at least \((r-d)^2-b^2/4\) if
\(0\le b\le2(r-d)\). For \(T\ge d\),
\(\int_J H=T^2-d^2\). Minimizing the resulting quadratic in \(T\),
and checking \(T<d\), gives
\[
 B_d-a(2T-2d)_+-b|c|\ge
 r^2/2-d^2-(r-2d)a-a^2/2-b^2/4 .
\]
With \(x=F_R/k\), \(\bar a=E_u/k+q_b/2+E_v/2\) and
\(\sigma^2=(E_u/k+q_b)^2/4\), the nonnegative endpoint
surpluses give \(\operatorname{mean}a_\varepsilon\le\bar a\)
and \(\operatorname{mean}a_\varepsilon^2\le\bar a^2+\sigma^2\).
Consequently either \(A_1+x>2(r-d)\) or
\begin{align}
 1/4 &\le U_0+\bigl[(r-d+E_v)/2+A_1/4\bigr]x+x^2/8, \label{eq:rank}\\
 U_0&=d^2+(r-2d)\bar a+(\bar a^2+\sigma^2)/2+A_1^2/4+(r-d)A_1\nonumber\\
    &\hspace{18mm}+C\bigl[(R+3r)Q_1/(1-\lambda k)^2+D_k\bigr].\nonumber
\end{align}
Each chart supplies a lower bound for \(F_R\) by taking the
weaker lower bound from the two alternatives and then the
strongest over a finite menu of \(k,C,d\). The sum of the two
chart bounds is compared with three pointwise spatial certificates
at \(R/r=1,1,3/2\). For example, in the octant \(x\ge y\ge0\), the
two-chart exterior objective per unit length is bounded by
\[
 \frac{|\tau_2-\tau_1|}{\sqrt2}\,
 \one_{x-y\le1}\frac{(x+y-R/r)_+}{x+y+1}.
\]
Tangent lines from above to the concave exterior branch reduce
this to the spatial verification of Section~\ref{sec:angular}.

\section{Exact interval verification}\label{sec:certificate}

Fix \(\delta=21/500\), so \(L_*=2+\delta\). The exact interval
calculation excludes the necessary conditions for zero projection
deficit in the variables \((e,S,M_2)\) from Section~\ref{sec:angular}.
The affine moment bounds used by the checker follow by evaluating
the contact quotient \((f(t)-f(t_0)-f'(t_0)(t-t_0))/(t-t_0)^2\)
at its two extreme values, at zero and one. The quotient decreases
with \(t\) by the integral form of Taylor's theorem and the decrease
of \(f''\).

The checker verifies 36 relabeling spatial rows, three exterior rank
rows, and 920 angular tail majorants at 12 slopes. The spatial checks
test each row as an inequality over positions and tangent angles.
Whether a row excludes a parameter box is a separate exact comparison
in the scalar replay.

The scalar subdivision starts with a closed moment box for each of the
following closed intervals. The intervals overlap at their common endpoints.
\begin{center}
\begin{tabular}{r r@{\qquad}r r}
\(e\) interval & Boxes & \(e\) interval & Boxes\\
\hline
\([0,.005]\)        & \(73\)    & \([.010,.0125]\) & \(10{,}677\)\\
\([.005,.0075]\)    & \(133\)   & \([.0125,.017]\) & \(9{,}211\)\\
\([.0075,.00875]\)  & \(617\)   & \([.017,.025]\)  & \(1{,}441\)\\
\([.00875,.009375]\)& \(919\)   & \([.025,.042]\)  & \(35\)\\
\([.009375,.010]\)  & \(1{,}597\) &&\\
\end{tabular}
\end{center}
Each node is tested by the angular moment bounds, the averaged rank
test, and the relabeling tests with ordinary, weighted-star, and
inner-tree velocity envelopes. The first eight intervals also use
the double-visit rank test with the other chart's exterior charge.
The first five allow the averaged test to use a variable angular
center as well. A relabel exclusion covers the admissible threshold
triangle with strictly excluded rectangles. A double-visit exclusion
checks a closed subdivision of the two rank-budget allocations.
All exclusions compare a lower bound with an upper bound using
directed rounding. Closed children cover their parent. The nine runs
end after \(24{,}703\) visits, including \(3{,}839\) relabel exclusions,
\(914\) averaged-rank exclusions and \(7{,}350\) cross-chart rank
exclusions.

To prove \eqref{eq:uniform-deficit}, suppose it fails and choose a
sequence \(F_j\) with \(\ell(F_j)=L_*\) and \(d_Q(F_j)\le j^{-1}\).
For any family with \(d_Q(F)\le\varepsilon\), \eqref{eq:hats} holds
with \(\varepsilon\|v\|\|h\|_\infty\) subtracted from its right-hand
side. Bilateral thinning deletes marked
mass at most \(2e+2\sqrt2\varepsilon\) and preserves its support and
capacity conclusions. The upper bounds on shear overlap increase by
at most the integral of the missing target lengths, which is
\(O(\varepsilon)\) on the bounded shear windows. In the rank tests,
stationary marks at height zero on the uncovered offsets restore the
uniform initial marginal. They have mass at most \(\varepsilon\) and
contribute \(O(\varepsilon)\) to the variation and forest charges.
The shear magnitudes used by the verifier are fixed and nonzero.
Weighted relative velocities in the exterior comparisons are bounded
uniformly over the positions of the segments. The constants in the
error bounds can therefore be chosen independently of \(j\). Generic
shears suffice because the scalar inequalities extend continuously to
the tested magnitudes.

The triples \((e_j,S_j,M_{2,j})\) are bounded by the fixed total length.
Pass to a convergent subsequence of these triples and of the bounded
auxiliary masses and moments in the finite tests. The estimates with
\(\varepsilon=j^{-1}\) imply the zero-deficit necessary conditions for
the limits. The strict interval exclusions rule out every such limit.
This proves \eqref{eq:uniform-deficit}. Lemma~\ref{lem:approx} and the
padding argument then give Theorem~\ref{thm:main}.

\section{Relation to visual-angle localization}
\label{sec:localization}

The joint draft \cite[Lemmas 4--6 and Proposition 7]{sidelocal}
uses projections along the inclined strips
\(1+2h<2y\pm x<3/2\) and their quarter-turns.
Inside the visual-angle neighbourhood \(Q_\zeta\), each pair of strips
lies in one side region and the two strips are disjoint. Here
\(Q_\zeta\) consists of \(Q\) and the exterior points from which \(Q\)
subtends an angle of at least \(\pi-\zeta\), as in
\cite[Section 2]{kiderlen}.
The draft subtracts the part of the strip contribution already
counted by the coordinate projections. In our notation its
identity for their total excess is
\(\omega_{\pi/2}(\mathbb R)+\omega_0(\mathbb R)
=\delta+S-E=e+S\), where
\(\omega_\alpha=\nu_\alpha-\LL\!\lfloor I_\alpha\).
The individual half-line excesses are integrals of the excess
measures against interval indicators. They fit the spatial
inequalities as limits of piecewise-linear projection tests.

The earlier manuscript used the draft's point-dependent exterior accounting in
Appendix~\ref{app:localized}. In the sheared projections this
amounts to retaining the two exterior angular intervals
determined by the position of a point relative to a face,
before bounding their weighted projection excess. Near a corner
it uses the contribution of both outward shears. We reproduced the
earlier \(2.0384\) exclusion. The extra exterior interval identified
here in the second chart strengthens the rebate when just one
coordinate exceeds the core. With the earlier comparison weights and
spatial witnesses, that addition suffices for \(2.03875\) after
\(39{,}009\) parameter boxes.

\appendix
\section{Packing, relative velocity and exterior projection waste}
\label{app:kinetic}

A group of raw wrong-side moment \(a_g\) and overcapacity
\(b_g=\int(g-1)_+\) incurs at most
\(b_g\sqrt{2a_g}+3b_g^2/2\) of extra moment under an unfavorable
separate packing. Clip the raw density to one. Its wrong mass
is at most \(\sqrt{2a_g}\), and new wrong mass contributes at
most \(b_g^2/2\) from the strip next to zero. The clipped excess
contributes at most \(b_g^2\). At each endpoint
\(\sum b_g\le E_i\), with \(E_h=e+|D|\), \(E_l=e-|D|\).
Choose the separate packing directions favorable at the
high-slack endpoint with probability \(E_h^2/(E_h^2+E_l^2)\),
and reverse every direction otherwise. The endpoint preferences
all reverse between the two shears. With \(d_0=|D|/e\),
\(b_0=(1-d_0^2)/\sqrt{2(1+d_0^2)}\) and
\(j_0=\sqrt{2(1+d_0^2)}\), the expected separately packed
moment is at most \(P=A+e b_0\sqrt{2A}+3e^2b_0^2\).

For a joint pack with overcapacity \(J\), the mean over the
two directions increases the moment by at most
\(J\sqrt{2P_i}+J^2\), where \(P_i\) is the separately packed
moment at that endpoint. Each sign has density at most two,
so its wrong mass is at most twice the square root of its
own wrong-side moment. A direction hurts only one sign and
its density gives the strip bound \(J^2\). Averaging the
two directions and using Cauchy--Schwarz gives the stated
bound. One may alternatively choose
the direction harming the sign with smaller wrong mass, which
has mass at most \(\sqrt{P_i}+J/2\); the bound is then
\(J\sqrt{P_i}+3J^2/2\).
Since \(J\le E_i\), summing and using Cauchy--Schwarz proves
the bounds with coefficients
\((3,7/2+\sqrt6)\) and \((1+\sqrt2,9/2+\sqrt3)\) on
\(e\sqrt A,e^2\). A third bound follows by separately keeping
the two wrong-side moments \(A_+,A_-\) within each endpoint.
The linear contribution is at most
\(E_i(w\sqrt{2\max(A_+,A_-)}+\sqrt{2\min(A_+,A_-)})\),
where \(w\) is the probability of an unfavorable separate
packing there. It is at most \(E_i(1+w)\sqrt{A_i}\).
The quadratic contribution is at most \((2+5w/2)E_i^2\).
The sums of squared linear coefficients and of quadratic
coefficients are bounded by \(9e^2/2\) and \(8e^2\),
respectively. This gives
\(P_*\le A+(3/\sqrt2)e\sqrt A+8e^2\).
The verifier also uses
\(P+\sqrt{2B P}+B\), where \(B=4e^2\) and in this expression
\(P=A+\tfrac12\sqrt{2AB}+\tfrac34 B\).
This follows by taking the adverse direction at each endpoint
with probability \(1/2\) in the separate pack and then applying
the mean joint bound, since \(E_h^2+E_l^2\le B\).

Let \(D_0=2c\). Each ordinary comparison has speed at most
\(D_0\). For \(p\notin Q\), let \(\pi-\zeta(p)\) be the
visual angle of \(Q\) at \(p\), and write
\(Q_\zeta=Q\cup\{p\notin Q:\zeta(p)\le\zeta\}\)
as in \cite{sidelocal}. The minimum integral of the absolute
projected amplitude over an interval of directions of width
\(\zeta(p)\) occurs when the interval is centered at a zero
of the amplitude. It gives average exterior projection waste
at least \(1-\cos(\zeta(p)/2)\) per unit arclength.
For \(p\) outside \(C_c\), the deficiency is at least
\(2\arctan(2d)\) for \(d=c-\tfrac12\) and
\(1/2\le c\le1\). This follows by viewing the nearest square
side, with maximal angle at its perpendicular bisector,
or by the right-angle bound when both coordinates are outside
\([-1/2,1/2]\). Hence \(\beta\kappa(d)\le\delta\), where
\(\kappa(d)=1-1/\sqrt{1+4d^2}\).
The shear density
relative to normalized angular integration is at least one.
With \(F_{\rm out}\) given below the raw kinetic charge is
\[
 C_{\rm raw}=D_0[Z-
        \max\{2\kappa(c-\tfrac12),F_{\rm out}(1)\}\beta].
\]
The bound can additionally use the angular tail cap
\(b_0\beta\le2(1+s)e+2R_s+(1-b_0)R_q\), where here
\(s=2c-1\), \(0\le q<s\) and \(b_0=(s-q)/(1-q)\).
In the outward-oriented shear an omitted source is outside
the projected interval of \(Q\) with amplitude at least
\(\cos a\,(s-t)_+\).
The cap follows by integrating
\((s-t)_+\ge b_0(1-t)-(1-b_0)(t-q)_+\).
For instance
\(R_q\le[S-qM+\sqrt{M(M_2-2qS+q^2M)}]/2\) by
Cauchy--Schwarz. Elementary moment bounds for this tail
can be used simultaneously.

For thinned marks, the raw source at a favorable packed
crossing with \(k\ge0\) satisfies \(p_T\le p_B\) for the
two labels in that orientation. The diamond gives
\((1+k)y_T\le1+p_T\) and \(-(1+k)y_B\le1-p_B\),
so the relative speed in the favorable direction is at
most \(2/(1+k)\). In the adverse phase split one group
into arbitrarily small pieces and compare each piece
with the whole opposite group in a star. The displacement
from an active raw anchor is at most the mass of its
own group. The adverse speed is at most
\((2+m_{\rm unsplit}+o(1))/(1+k)\).
For group masses \(T,B\), choose the one to split with
probabilities \(T/(T+B),B/(T+B)\).
The mean unsplit mass is at most \((T+B)/2\).
The axial coverage inequality bounds each orientation's
mark mass by \(1+e\). Hence for \(m=(1+e)/2\) the
angular coefficient after averaging is at most
\[
 g_m(s)=\tfrac12\left[
     \min(D_0,2/(1+s))+\min(D_0,(2+m)/(1+s))\right].
\]
The price \(D_0Z\) may be reduced by the \(e\)-saving
\(e[(2D_0-2)_+^2+(2D_0-2-m)_+^2]/(2D_0)\), integrating
the two linear positive parts. For each
\(q\in\{2/D_0-1,(2+m)/D_0-1\}\) there is also a tilted
saving of \(SD_0(\rho-q)_+^3/[6\rho(1+\rho)]\) with
\(\rho=M_2/S\). To see this, integrate
\(J(t)=\int_0^t(D_0-A_0/(1+s))_+(t-s)\dd s\) with
\(A_0=D_0(1+q)\). The function \(J(t)/t\) is convex
by monotonicity of the integrand's angular coefficient.
Apply Jensen to \(t\dd\mu/S\) and use \(1+s\le1+\rho\)
on the resulting integral. Zero mass cases use zero credit.

For weighted exterior subtraction use the following lower
bound on total exterior shear mass per omitted mark inside
the angular range \([-s,s]\). Write \(d=c-\tfrac12\),
\(w=\min(4d,s+d,2s)\), \(C_0=\min(4d^2,(s^2+d^2)/2,s^2)\),
and \(C_1=w^2/4\). Then
\[
 F_{\rm out}(s)=\max\{C_1,C_0-(s-d-C_1)_+^2/4\}.
\]
For \(x>c,\ |y|\le1/2\), the exterior horizontal interval
contains the two pieces of lengths \(d/(1/2\pm y)\)
capped at \(s\). Their sum is at least \(w\), the half-sum
of their squares is at least \(C_0\), and their
difference in absolute value is at most \((s-d)_+\).
A horizontal portion contributes at least the interval length.
For a vertical portion integrate \(|k\pm t|/(1-t)\) over the
interval. The first lower bound is \(C_1\) by minimizing
integrated absolute distance on a fixed-length interval.
The second follows by completing the square in \(t\)
after subtracting \(F_{\rm out}(s)(1-t)\) in the case
where the second lower bound exceeds the first.
If both source coordinates are exterior, the outward
half interval in the shear for the source's orientation class supplies \(s\).
Symmetry covers all omitted points. A decreasing lower
step approximation to \(g_m\) thus gives the weighted
spill from its step differences times \(F_{\rm out}\).
Subtract it after computing the savings on the full
surplus \(\Delta\). The minimum of the resulting charge and
\(C_{\rm raw}\) is \(C_{\rm bil}\). For a decreasing lower step envelope
with values \(g_i\) on \(((i-1)/n,i/n]\), use the cumulative exterior
bound at \(i/n\) with coefficient \(g_i-g_{i+1}\), setting \(g_{n+1}=0\).

\subsection{Exterior subtraction using intervals localized along a face}
\label{app:localized}

The estimate above bounds the total exterior angle uniformly on
the complement of \(C_c\). We obtain a sharper weighted bound by
following the two missing angular intervals separately. Reflect or
interchange coordinates so that \(p=(x,y)\) has \(x>c\) and \(y\ge0\).
If \(0\le y\le1/2\), the horizontal shears for which \(p\) projects
outside \(p_k(Q)\) contain
\[
 [-b_y,a_y],\qquad
 a_y=\min(1,d/(1/2-y)),\qquad b_y=\min(1,d/(1/2+y)).
\]
At \(y=1/2\) take \(a_y=1\). This follows by comparing \(x+ky\)
with the support value \((1+|k|)/2\).
For \(j=0,\ldots,255\), and
\(y\in[j/512,(j+1)/512]\), the interval contains
\([-b_{(j+1)/512},a_{j/512}]\). Write these latter two
endpoints as \(-b_*,a_*\), where \(a_*\ge b_*\).

Let \(g\) be the decreasing step function with value
\(g_{1/2}(i/128)\) on \(((i-1)/128,i/128]\), defined from the
velocity bound above. Then \(g\le g_m\) and
\(g\ge g_*=(1+\min(D_0,5/4))/2\).
For a horizontal portion the projected amplitude per unit
marked length is at least one throughout the interval. For a
vertical portion, with slope ratio \(t=\tan a<1\), the amplitude
per unit marked length is \(|k\pm t|/(1-t)\).
On the symmetric part of the interval the sign makes no
difference. On its extra positive part \(|k-t|\le |k+t|\),
so the smaller numerator for \(0\le t\le a_*\) is
\[
 I-tG+2\int_0^t(t-k)g(k)\dd k,\qquad
 I=\int_0^{a_*}kg(k)\dd k+\int_0^{b_*}kg(k)\dd k,\qquad
 G=\int_{b_*}^{a_*}g(k)\dd k.
\]
It is at least \(I-tG+g_*t^2\). The other chart, \(y+kx\), also
projects this point outside the square for \(k>(1/2-y)/d\), because
\(x>c\). On the entire \(j\)-th band this contributes at least
\((H_0-tH_1)/(1-t)\) per unit vertical marked length, where
\[
 v=\min\{1,(1/2-j/512)/d\},\qquad
 H_0=\int_v^1 g(k)\dd k,\qquad H_1=\int_v^1 kg(k)\dd k.
\]
The bound uses the vertical amplitude \(|1\pm kt|\ge 1-kt\).
The two contributions come from distinct shear charts. For \(t\ge a_*\)
the first numerator is nondecreasing and \(1-t\) decreases. The second
ratio is nondecreasing because \(H_1\le H_0\). For \(t\le a_*\) complete
the square in the sum of the two lower bounds. The resulting coefficient
\(C\) is valid for vertical portions throughout the band if
\begin{equation}\label{eq:local-spill}
 I+H_0-C\ge \frac{(G+H_1-C)_+^2}{4g_*}.
\end{equation}
For horizontal portions the first chart supplies at least
\(\int_0^{a_*}g+\int_0^{b_*}g\), which the checker bounds below separately.
If \(y>1/2\), both coordinates are outside their coordinate
projections. Both outward shears contribute at \(k\in[0,1]\).
The sum of their amplitudes is at least
\((1+k)|\tau_1+\tau_2|
\ge(1+k)(\cos a-\sin a)\), by the triangle inequality.
This gives weighted exterior contribution at least \(3g_*/2\)
per unit marked length.

The supplementary program \texttt{side\_localization\_spill.py}
integrates the step function exactly over the rational endpoints
and checks \eqref{eq:local-spill} in every band, with
\(C\le3g_*/2\). The lower coefficients for cores with halfwidths
\(0.80,0.88,0.915\) are respectively \(0.541250,0.852652,0.997157\).
For the weighted star, replace \(2c\) by \(D_1\) in the speed
envelope. At \(c=.88\) and cutoff \(a_0=.509\), the speed
\(D_1=1.389\) gives exterior coefficient \(0.770842\).
The orientation-dependent tests use the additional exterior
contribution described in Section~\ref{sec:relabel}.

\section{Refinements of the projection-order and rank inequalities}\label{app:stronger}

\subsection{Mass outside the truncation square}

Let \(\beta\) denote the raw marked mass omitted from the core of
halfwidth \(c\). Write \(\beta_D\) for its part inside the diagonal
diamond, and put
\[
 s_c=\frac{2c-1}{3-2c},\qquad R_s=\int(t-s)_+\,\dd\mu(t).
\]
For \(c>1/2\), a point of the diamond outside the core has just one
exceeded coordinate. If \(x>c\), its other coordinate satisfies
\(|y|\le 1-x\). Both \(x\pm s_c y\) exceed \((1+s_c)/2\) since
\(c-s_c(1-c)=(1+s_c)/2\). The sum of the two tangent amplitudes is
at least \(2s_c(\cos a-\sin a)\). Reflections and the transposed chart
give the same charge for the other three possible exceeded coordinates.
The four full shears have combined surplus \(2(1+s_c)e+2R_{s_c}\).
Consequently
\begin{equation}\label{eq:beta-diamond}
 \beta_D\le B_c:=\frac{(1+s_c)e+R_{s_c}}{s_c}.
\end{equation}
The total raw marked mass off the diamond is at most \(2e\): each such
mark projects outside at least one of the two diagonal target intervals,
where its true amplitude is at least its mark. Thus \(\beta\le B_c+2e\).
Global bilateral thinning discards all the off-diamond marks before the
core crop. This proves \(W'\ge2-e-S-\min(\beta,B_c)\). In the bilateral
endpoint estimate use \(c_b=(e+S+\min(\beta,B_c))/2\). If a cell gives
\(\beta\ge b\), the mass deleted inside the core by global thinning is
at most \(2e-(b-B_c)_+\). The change in the sum of absolute signed
half-imbalances is at most half that mass.

The scalar code upper-bounds \(R_s\) by integrating pointwise angular
inequalities. In addition to \((t-s)_+\le (1-s)t\) and
\((t-s)_+\le t^2/(4s)\), it uses \((t-s)_+\le(1-s)t^2\) for \(s\ge1/2\),
and the centered quadratic bound with denominator \(4(s-S/M)\) when
\(s>S/M\). A further bound uses \(f(t)=\sqrt{1+t^2}-1\),
\(\int f(t)^2\dd\mu=M_2-2(\delta-e)\), and
\(t^4\le(1+\sqrt2)^2 f(t)^2\). The maximum of
\((t-s)_+/t^4\) on \([0,1]\) is at \(\min(1,4s/3)\).

We also bound the raw core spill at slope \(q=2c-1\). Each omitted
point projects outside in at least one of the four shears with absolute
slope \(q\). In that shear its amplitude per major mass is at least
\((q-t)_+\). For \(0\le u_0<q\) and \(\rho_0=(q-u_0)/(1-u_0)\),
\[
 (q-t)_+\ge \rho_0(1-t)-(1-\rho_0)(t-u_0)_+ .
\]
On \(u_0\le t\le q\) this is equality. On either remaining interval
it follows from the endpoint slopes. Integrating gives
\(\rho_0\beta\le2(1+q)e+2R_q+(1-\rho_0)R_{u_0}\).
The checker uses several choices of \(u_0\) to cap \(\beta\).

\subsection{A weighted star of comparisons}

Use the bilaterally thinned, cropped marks. Choose a transverse speed
cutoff \(a_0\) and put \(D_1=c+a_0\ge1\). For one owner orientation,
let \(T,B\) be the masses of the two sign classes. Keep one class intact and
split the other into physical subsegments, the leaves of a star. Give a
leaf of maximal absolute transverse velocity \(v\) weight
\(\min(1,D_1/(c+v))\) on its edge to the whole group. Refining the
subsegments lets \(v\) tend to the absolute transverse velocity at each
point. The relative velocity of each weighted pair is bounded by \(D_1\).
Sample the split group with probabilities \(T/(T+B)\) and \(B/(T+B)\),
respectively, omitting a zero-total case. The expected loss of pair
products is bounded by
\[
 \frac{TB}{T+B}\int \frac{(v-a_0)_+}{c+v}\,\dd m'
 \le \frac{1+e}{4}\int \frac{(v-a_0)_+}{c+v}\,\dd m'.
\]
The wrong-order pair terms carry weights at most one, so the existing
endpoint error bounds still apply. The selected spatial inequality can
therefore be used with the same endpoint objective once the lost pair
products are covered by an extra projection charge.

Consider a horizontal owner source with \(v=|y|>a_0\ge1/2\). In the
\emph{vertical} owner chart both true projections lie outside the target
for \(0\le k<(2v-1)/(3-2v)\), since \(|x|\le1-v\). Their amplitudes
sum to at least \(2k(\cos a-\sin a)\). These sources do not participate
in the vertical star. Their exterior contribution can be subtracted in
the forest bound. It is disjoint from the omitted-core subtraction on
the same chart. Use the other chart for vertical sources. The remaining
projection surplus after both deductions is nonnegative and independent
of the choice of which group to split. The upper envelope for the
expected speed may therefore multiply that remaining surplus. If \(g_*\)
is a lower bound for the velocity coefficient, these contributions
amount to at least \(g_*(v-1/2)^2\) per surviving mark. They cover the
loss above for \(e\le 1/10\) if
\begin{equation}\label{eq:star-payment}
 a_0-\tfrac12\ge \frac{11}{160g_*D_1}.
\end{equation}
For \(v\ge a_0\), use \(c+v\ge D_1\) and complete the square in
\(g_*(v-1/2)^2-(11/(40D_1))(v-a_0)\). For \(v<a_0\) the loss is zero.

A sharper payment uses the whole opposed chart interval. Let
\(x=v-1/2>0\), and write \(z\) for the other position coordinate. The
diamond gives \(|z|\le 1/2-x\). In the opposed chart the available
exterior interval has endpoint magnitudes
\(x/(1/2-|z|)\) and \(x/(1/2+|z|)\), both at most one. Their sum is at
least \(4x\). Retain a subinterval containing zero of length \(4x\).
The integral of the true transverse amplitude \(|k\pm t|/(1-t)\)
per mark is at least \(4x^2\), by minimizing the integral of absolute
distance over an interval of that length. Throughout this subinterval
the velocity coefficient is at least \(\min(D_1,2/(1+4x))\).
The resulting payment per mark is at least
\[
 4x^2\min(D_1,2/(1+4x)).
\]
For the sharper cutoff set \(d_0=a_0-1/2\),
\(x_0=(2/D_1-1)/4\), and \(\gamma=11/(40D_1)\). It suffices to cover
\(\gamma(x-d_0)_+\). For \(x\le x_0\) the condition
\(16D_1d_0\ge\gamma\) ensures the comparison with \(4D_1x^2\) by
completing the square. For \(x\ge x_0\) use the
global minimum \(g_*\) of the actual speed envelope. The inequalities
\(8g_*x_0\ge\gamma\) and \(4g_*x_0^2\ge\gamma(x_0-d_0)\) make
\(4g_*x^2-\gamma(x-d_0)\) nonnegative throughout that range.
All three tests are rational at the chosen cutoff.

The favorable/adverse anchor estimates from Appendix~\ref{app:kinetic}
apply to this weighted star. A leaf itself has projected density at
most one, so it remains at its raw position. The whole group's anchor
shift is at most its mass. The chosen probabilities bound the mean
whole-group mass by \((1+e)/2\). Thus the averaged envelope is obtained
from the ordinary one by substituting \(D_1\) for \(2c\). In particular
\(g_*=(1+\min(D_1,5/4))/2\) is available. The elementary speed saving
against \(D_1(3e+M_2)\) is
\[
 e\,\frac{(2D_1-2)^2+(2D_1-2-(1+e)/2)_+^2}{2D_1}.
\]
The two-chart exterior calculation of Appendix~\ref{app:localized}
uses the corresponding envelope as well. The ordinary and relabel
tests can keep any bounds proved using the old or the new sweep.

\subsection{Threshold rectangles and the quadratic mass bound}

The pointwise spatial prices verified on a rectangle remain available
on every smaller rectangle it contains. The scalar term
\(\lambda_H^2+\lambda_V^2\) can use the minimum over the smaller
rectangle and \(\lambda_H\ge\lambda_V\ge0\). If the new lower endpoints
are \(l_H,l_V\), this minimum is \(\max(l_H,l_V)^2+l_V^2\).
The mass relation also gives
\(\beta\ge b=(2(\max(l_H,l_V)+l_V)-e-S)_+\).

Let \(A_0=2-e-S-u\), where \(u\) is the tangent point for the squared
mass in Section~\ref{sec:relabel}. If \(\sigma\) is the extra exterior
coefficient relative to the row's verified subtraction, use
\[
 \sigma\beta+\frac{(A_0-\min(\beta,B_c))_+^2}{8}.
\]
For \(\sigma\ge0\) this expression on \(\beta\ge b\) is minimized at
\(\max(b,\min(B_c,A_0-4\sigma))\). For \(\sigma<0\) it is
nonincreasing, so use a certified upper bound on \(\beta\).
In rows whose spatial price uses the raw core rather than the
diamond-dependent vacancy term, a tighter upper endpoint \(h'\le h\)
also gives the scalar credit \(2e(h-h')\). In the pointwise inequality
the change to \(3D+u/4+2h\) can be offset by the opposite change to
its free angular price. The local distance-to-rectangle price can only
decrease, and the remaining coefficients in the integrated inequality
give the displayed credit.

\subsection{A comparison tree with two interior groups}

A second tree for each owner orientation starts with its two label
groups restricted to transverse speed \(v\le s\). Put an edge of
weight one between them. Each outer mark with \(v>s\) is a leaf on
the opposite inner group, with weight \(2s/(s+v)\), taking a limit
over fine physical subdivisions. The weighted speed is at most
\(D_2=2s\). The discarded outer--outer products sum to at most
\(O^2/4\), where \(O\) is the combined outer mass. This follows by
bounding the product of the two outer masses in each orientation by
one quarter of their squared sum. For the other pairs the reduction
in the product is at most \((1+e)(v-s)/(v+s)\) per outer mark.
Indeed the opposite inner group has mass at most \(1+e\).

Every outer point is outside the core of halfwidth \(s\) and is inside
the thinning diamond. Thus \(O\le B_s\) from \eqref{eq:beta-diamond}.
The comparison loses at most \(B_s/4+(1+e)(v-s)/(2s)\) per outer
mark. Put \(g_*=(1+D_2)/2\). The unused opposed-chart spill is at
least \(4g_*(v-1/2)^2\) per outer mark. At \(v=s\), its value and
derivative dominate the loss if
\[
 B_s\le16g_*(s-1/2)^2,\qquad
 \frac{1+e}{2s}\le8g_*(s-1/2).
\]
The derivative of the quadratic payment increases for \(v\ge s\), so
the two inequalities suffice on the whole outer region. On one
randomly chosen half of the shear the favorable anchor bound applies,
and the other half uses \(D_2\). The resulting envelope
\((\min(D_2,2/(1+k))+D_2)/2\) is at least \(g_*\) on \([0,1]\).
The elementary kinetic saving relative to \(D_2(3e+M_2)\) is at least
\(e(2D_2-2)^2/(2D_2)\). For the omitted-core subtraction one may use
the smaller envelope from the previous weighted-star test at speed
\(D_2\), since its adverse arm is at most \(D_2\).

\subsection{Coupling the two diagonal rank charts}

Use the notation of Section~\ref{sec:rank}. A selected mark in the
other chart at exterior height \(|u|>r\) has an initial longitudinal
coordinate \(|v|\le r\). In the current chart it is unselected at
shear zero. Set \(d=(|u|-r)/r\). The outward shear projects it outside
the target at every magnitude \(s\in[0,k]\), and the inward shear does
so at least up to \(s=\min(k,d)\). In units of the mark's unnormalized
longitudinal derivative in the other chart, the two true amplitudes
are \(|z+s|\) and \(|z-s|\) for some \(z\ge0\), in either order.
For \(d<k\), the smallest possible mean integrated exterior amplitude
is at least
\[
 \tfrac12\min_{z\ge0}\left\{\int_0^k|z-s|\dd s+\int_0^d(z+s)\dd s\right\}
 =\frac{(k+d)^2}{8}.
\]
For \(d\ge k\) it is at least \(k^2/2\). Both bounds dominate
\((k^2/2)d/(d+2)\) for \(k\le1/5\). In the first range use
\(d/(d+2)\le1/10\). Hence the crossing budget \(Q_1\), which is the
mean integrated budget divided by \(k\), admits the subtraction
\(kF^{\rm opp}_r/2\). These sources lie outside the target in the
shears being charged and belong to none of the crossing groups in the
current chart. Lower bounds for \(F_r\) in the two charts can therefore
be propagated back and forth. This proof uses only a lower bound for
the opposite exterior loss, so each finite iteration is valid.

\subsection{Changing the angular center in the rank tests}

Replace the angular center \(1/10\) by a rational \(m\in[0,1)\)
and put \(\lambda=(1+m)/(1-m)\). The sum of the two unequal-component
prices is at most \(\sqrt2(M_2-2mS+m^2M)/(1-m)^2\) by substituting the
physical minor ratio into their densities. Choose shear magnitudes
satisfying \(1-(1-\lambda k)^2/2\ge(1+2\lambda)k\). In particular
\(\lambda k<1\). For a ratio \(z=a_1/b_1\le k\), set \(x=z/k\).
The two-sided integrated true surplus and soft overmark increment,
in units \(k^2b_1\), is
\[
 (1-x)^2+(1-\lambda k)^2x^2-
 \tfrac12\bigl((2-\lambda k)x-1\bigr)_+^2.
\]
It is convex on \([0,1]\), including at the breakpoint, and the
chord between its endpoint values is at most \(1-(1+2\lambda)z\).
Multiplying the latter by \(1+z\) gives at most \((1-\lambda z)^2\).
For \(z\ge k\) the true surplus increment vanishes and the integrated
soft overmark increment is at most \((1-\lambda z)_+^2/2\) in the
same units. These estimates give the same bounds \(Q_1\) and
\(E_u+kq_b\) with the substituted \(q_b\). The rational tangent test
for endpoint clipping is verified again at the new \(\lambda\).

These substitutions apply both to the double-visit bound and to the
width, clipping and crossing terms of the averaged test. The averaged
target reward in Appendix~\ref{app:rank} remains the original angular
reward. When an exterior upper bound was derived with center \(1/10\),
its cost continues to use that center. Any one permitted choice of
\(m\) can exclude a whole moment box.

\subsection{Sharper angular tail prices}

For rational coefficients the checker tests
\(A+Bt+Ct^2+V(\sqrt{1+t^2}-1)\ge(t-q)_+\) on \([0,1]\).
The second derivative of the difference is bounded above by
\(2|C|+|V|\) away from \(q\), and the first derivative has a downward
jump there. On a mesh interval of length \(h\) the difference is
at least its linear interpolant minus \((2|C|+|V|)h^2/8\).
Rational square-root enclosures verify the necessary nodal margin.
Integrate against the major mass to bound \(R_q\) in the tree payment.

\section{The averaged diagonal interval test}\label{app:rank}

There is also a first-moment version of the rank comparison.
Let \(\bar E=(E_u+E_v)/2\),
\(\bar q=(q_a+q_b)/2\), and \(\bar F_R\) be the mean
exterior rank loss of the two charts. The width bound obtained
by applying the variation estimate to the two signs is
\[
 W_{\rm av}=(2r+\bar E+\bar q)/2+\bar E/k+\bar F_R/(2k).
\]
Here the first two terms bound the mean width of the ranges.
For each sign the chosen target marginal is uniform, and the
mean of the two rank values at any source lies in the
Minkowski mean of the ranges. Each opposite pair changes
its order on at most one sign. Thus the intervals can be
enlarged by the mean exterior correction, paying for the
omitted comparisons against each range endpoint. The signed
rank identity of Section~\ref{sec:rank} and two forests
bound the remaining clipped distance to the enlarged range.
The two trees charge at most \((R+3r)Q_1/(1-\lambda k)^2\)
per chart. The target comparison is capped at radius
\(\ell=(2r-W_{\rm av})_+/2\).

For \(z\in[0,1]\) set
\[
 d_1(z)=\sqrt{2(1+z^2)}-1-z,\quad
 s_1(z)=\frac{1-z}{\sqrt2},\quad
 q_1(z)=\frac{(1-z)^2}{\sqrt2(1+z)}.
\]
Let \(m(t)\) be the minimum on \([0,1]\) of
\(tz+5d_1(z)-0.045s_1(z)-2.60q_1(z)\).
These three prices against \(b_1\) on \(b_1>a_1\)
sum over the charts to the corresponding angular
resources \(\sqrt2(\delta-e),S,M_2\).
The \(a_1\ge b_1\) branch is also covered by \(m(t)\le t\).
Centering an interval of width \(W_{\rm av}\) minimizes the
integral of the increasing capped distance reward against
the uniform target. Convexity of the integral of
\(m(t)-m(0)\ge0\) in the deficiency radius allows the
averaged radius above. The resulting necessary inequality is
\[
 2\int_0^\ell[m(t)-m(0)]\dd t
 \le 5\bar D-0.045 S/2-2.60 M_2/2-(2r+\bar E)m(0)
     +\ell\bar E+\operatorname{clip\ cost}
     +\operatorname{crossing\ cost},
\]
with \(\bar D=(\delta-e)/\sqrt2\).
The exact lower envelope and Riemann sum, the clipping
bound, the tail prices for \(\bar F_R\), and the underlying
signed order comparison are developed in
\texttt{dual-rank-contractor.md},
\texttt{dual-rank-priced.md}, and \texttt{dual-rank-flux.md}.
The spatial upper bounds for \(\bar F_R\) are the same
verified rows as in Section~\ref{sec:rank}.

\section{An interior bound with a tangent restriction}\label{app:axis}

For opaque sets contained in \(Q\) with finite Hausdorff length, the
Manhattan tangent length of the rectifiable part is greater than
\(2.1275\). In particular this is a
Euclidean length bound when the tangents are axial almost everywhere.
The following argument is a new conditional estimate from this
investigation.

First take an interior axis-parallel list of length \(L=2+\Delta\).
Its horizontal and vertical lengths are respectively \(1+e_H,1+e_V\).
Put \(r=1/\sqrt2\), \(U=r(x+y)\), \(V=r(y-x)\), and let \(M_0,m_0\)
be the larger and smaller of \(|x|,|y|\). Testing the diagonal shadows
with the absolute offset gives \(\int M_0\dd\ell\ge1\). Also
\[
 m_0\ge r\bigl((2|U|-r)_++(2|V|-r)_+\bigr),
\]
since \(|U|+|V|\le r\). Integration against the diagonal shadow
densities gives \(\int m_0\dd\ell\ge1/2\). In each family let \(n\)
and \(z\) be the transverse and axial coordinates, respectively.
The axial shadows imply \(\int|z|\dd\ell\le (1+\Delta)/2\). Subtract
this from the lower bound on \(\int(M_0+m_0)\dd\ell\) to get
\(\int(1/2-|n|)\dd\ell\le\Delta\).

Trim each family to one physical source at almost every axial offset.
Call the retained inward-distance and signed transverse moments
\(D_i=\int(1/2-|n|)\dd\ell\) and \(Y_i=\int n\dd\ell\), for \(i=H,V\).
Thus \(D_H+D_V\le\Delta\). Each full diagonal signed moment is at most
\(r^2\Delta\) in magnitude. Reversing the diagonal coordinate change
and dividing out the projection amplitude gives
\(|\int x\dd\ell|+|\int y\dd\ell|\le\Delta\). Each family's axial
signed moment is at most \(e_i/2\) in magnitude. Removing \(e_i\)
material costs at most \(e_i/2\) in its signed transverse moment.
Consequently \(|Y_i|\le3\Delta/2\) and \(|Y_H|+|Y_V|\le2\Delta\),
so \(Y_H^2+Y_V^2\le5\Delta^2/2\).

Partition one trimmed family into transverse signs. Its two masks in
axial coordinate have masses \(A,B\) with \(A+B=1\). For a pair of
opposite marks write \(u\) for axial separation and \(d\) for the sum
of their absolute transverse coordinates. In the own-axis shear, the
order reverses between \(-h\) and \(h\) when \(u<hd\). Use outward
one-sided packing at both endpoints, switching at zero. At zero each
group already has density at most one, so switching has no fee.
Relative speed is at most one. The order and overlap inequality thus
counts all those pairs against the shear integral of the family's
multiplicity defect. Average over \(h\ge0\) with survival function
\((1+h^2)^{-3/2}\). The integrated Crofton-weighted defect is at least
the opposite pair integral of
\[
 k(u,d)=(1+(u/d)^2)^{-3/2},
\]
extended by zero at \(d=0\). The two families' defects are additive lower
bounds on the full defect even though their projections can overlap.

The uniform kernel loss bound is
\(k(u,d)\ge k(u,1)-C(1-d)\), with \(C=1001/1000\). At \(0<d<1\),
the maximum difference over \(u\ge0\), divided by \(1-d\), equals
\(\bigl((1-d^{6/5})/(1-d)\bigr)^{5/2}/(1+d)^{3/2}\) by differentiation.
Set \(d=t^5\), square and clear denominators. The resulting polynomial
\[
 1001^2(1+t^5)^3(1+t+t^2+t^3+t^4)^5
 -1000^2(1+t+t^2+t^3+t^4+t^5)^5
\]
has strictly positive Bernstein coefficients on each of the eight
equal subdivisions of \([0,1]\). The embedded \texttt{explore-axis-mean.py}
checks that the minimum coefficient is \(2001\).

For \(k(u,1)\), the cross integral of two complementary masks is least
when they are adjacent intervals. Each mask's self-integral is largest
on an interval of its own length, since its quantile function expands
distances. The cross integral is half the difference of the full
self-integral and the two individual self-integrals. For adjacent
intervals its value is
\(1+\sqrt2-\sqrt{1+A^2}-\sqrt{1+B^2}\ge rAB\).
To check the last inequality, set \(q=AB\in[0,1/4]\), square the sum
of square roots, and bound \(\sqrt{2-t}\) above by
\(\sqrt2-t/(2\sqrt2)-t^2/(16\sqrt2)\) with \(t=2q-q^2\ge7q/4\).
The desired squared difference is at least
\((1/2-r+49/(128\sqrt2))q^2\ge0\).

Write \(D_+,D_-\) for the inward-distance moments in the two masks.
The pair surcharge is \(C(BD_++AD_-)\), where
\[
 BD_++AD_-=\tfrac12D_i-\tfrac14(A-B)^2+\tfrac12(A-B)Y_i.
\]
Complete the square in \(A-B\), then add the two families. Their
combined lower bound on the Crofton defect is
\(r/2-C\Delta/2-5C^2\Delta^2/[8(C-r)]\). The defect of the full list
is \(2\Delta\). The exact arithmetic check gives a strict contradiction
for \(\Delta\le51/400\).

For a finite list with uniform deficit, fill its axial holes at a cost
of at most twice that deficit. The signed and unsigned moment bounds
change by a vanishing amount. For a general interior set use the
rectifiable reduction from Lemma~\ref{lem:approx}. Retain compact
assigned parameter subsets in finitely many arclength charts and cover
them by intervals of total Manhattan variation close to the retained
mass. In each fine subinterval join its extreme assigned points by an
axis-parallel two-leg path, which stays in the square. Its length is
at most the chart's Manhattan variation there. The maximum distance
of a retained point from the chord is bounded by the subinterval
length times the tangent modulus of continuity. Thus the loss over
all projected intervals vanishes uniformly as the mesh tends to zero.
The strict arithmetic margin persists, yielding the claimed
Manhattan tangent length bound.

\section{Reproducing the arithmetic certificate}\label{app:replay}

The exact arithmetic checker, its input tables, and the auxiliary
derivations are distributed in \verb|opaque_square_2042_certificate.zip|
on Zenodo, version DOI
\href{https://doi.org/10.5281/zenodo.25055865}{\texttt{10.5281/zenodo.25055865}}.
The archive has SHA-256 digest
\begin{verbatim}
6abafef5f54852a0010bab30b8236e080d09b9f2d8ef810937fd6d5b529fce27
\end{verbatim}

Extract the archive into a directory and run the following command
from that directory with Python 3.10 or later and assertions enabled.
\begin{verbatim}
python -B verify.py
\end{verbatim}
The checker uses only the Python standard library. The checker and
the archived derivations denote the second angular moment \(M_2\) by
\texttt{K}.

The independent arithmetic for Appendix~\ref{app:axis} runs with
\verb|python -B explore-axis-mean.py| from the same directory.

\end{document}